\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=29mm,top=26mm,bottom=27mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor,tikz}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Cubic hypotraceable graphs of prescribed girth},
 pdfauthor={Mack Grenfell},pdfsubject={Five-block joins, exact girth and counts of isomorphism classes. AI-assisted preprint.},
 linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.8ex plus -1ex minus -.2ex}
  {1.35ex plus .2ex}{\color{charcoal}\Large\bfseries}}
\makeatother
\newtheoremstyle{paper}{7pt}{7pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\lead}[1]{\par\medskip\noindent{\color{charcoal}\bfseries #1.}\enspace}
\newcommand{\fig}[2]{\par\smallskip\refstepcounter{figure}\label{#1}\noindent
  \begingroup\small\textbf{Figure \thefigure.} #2\par\endgroup}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\xor}{\mathbin{\oplus}}

\newcommand{\cnt}{\emph{Counting}}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Cubic hypotraceable graphs\\of prescribed girth\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 22 December 2026}\par}
\endgroup\vspace{12pt}

\noindent\begingroup\small\textbf{Abstract.}
We construct cubic graphs that have no spanning path but acquire one on deleting
any vertex. We prescribe their order and girth simultaneously. At every even girth
in our range the graphs can be bipartite. We prove that a graph obtained by
Thomassen's circular join of five cubic hypohamiltonian graphs determines the
five parts uniquely. To count examples at larger girths we rearrange the interiors
of four or nine graphs from an earlier construction. This gives two uniform
bounds on the number of isomorphism classes.\par\endgroup

\section{Results}
All graphs are finite and simple. A graph is \emph{hypotraceable} if it has no
spanning path and every one-vertex deletion has one. Substituting cycle for path
defines \emph{hypohamiltonian}. Write $T(N,g)$ for the number of isomorphism
classes of cubic hypotraceable graphs of order $N$, girth exactly $g$, vertex
connectivity three and cyclic edge-connectivity four. The last parameter is the
minimum size of an edge cut with a cycle on each shore. Write $T_b$ for the
bipartite subclass. Throughout, $N$ is even, $g\ge4$ is integral, and $g$ is even
when counting $T_b$. Put $L=\log_2 N$, $H=2\lceil g/2\rceil$. Other logarithms are natural.

\begin{theorem}\label{exist}
For $N\ge 2^{64}$ and $4\le g\le L-\log_2 L-24$, we have $T(N,g)>0$,
and $T_b(N,g)>0$ for even $g$.
\end{theorem}
\noindent \sect{orders} gives larger explicit ranges using \cnt~\cite{count}.
At girths $8,9,10,11,12$ the sufficient starting orders for $T$ are
$480,1080,1080,1994,1956$, respectively. See \sect{finite} for the full table.

\begin{theorem}\label{counts}
Let $U$ denote either count. For each row take $C$ strictly greater than
the entry in its column. The estimate holds uniformly for $N\ge C2^H$
as $N\to\infty$.
\end{theorem}
\begin{center}
\renewcommand{\arraystretch}{1.17}\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
Estimate & $T$ & $T_b$\\
\midrule
$\log U=\tfrac N2\log N+O_C(N)$ & $128/9$ & $32$\\[3pt]
$\log U\ge\tfrac N2\log N-\tfrac N4(\log\log N+\log\log\log N)-O_C(N)$ & $32/9$ & $8$\\
\bottomrule
\end{tabular*}
\end{center}
\noindent The second row permits two more units of $H$ at a given order and
fixed relative slack. Its larger error comes from counting smaller matchings
in the source graphs. The explicit existence bounds do not give a numerical
threshold for either asymptotic estimate.

\lead{Approach}
The girth range of Theorem~\ref{exist} is the range obtained for cubic
hypohamiltonian graphs in \cite[Theorem~1]{cubic}. Simply joining five
such graphs costs an additive constant in the girth bound. We recover
that loss by building smaller blocks whose paths end on prescribed sides.
For the bipartite case we adapt a construction of Jooken \cite{jooken}.
\vfill
\noindent\begingroup\small\textbf{Contribution and verification.}
Mack Grenfell directed the work. OpenAI Codex generated the mathematical
arguments, text, figures and checks. The proofs are written, with finite
computations and partial Lean verification. No human verification,
peer review or priority is claimed.\par\endgroup

\newpage
\section{Five blocks in a circle}\label{join}
We use Thomassen's construction \cite{thomassen}. The identification with
his Lemma~3.1 and the wiring follow the application in \cite[Corollary~3.2]{aw}
and the account in \cite[Theorem~2.27]{zam}. We give the proof, as the local
conditions will also be used in reverse.

\begin{theorem}[Thomassen]\label{five}
In each of five disjoint hypohamiltonian graphs $H_i$ take adjacent cubic
vertices $x_i,y_i$ with other neighbours $a_i,b_i$ and $c_i,d_i$, respectively.
Delete the ten chosen vertices. Add $c_i a_{i+1},d_i b_{i+1}$ for $i$ modulo five.
The result is simple, 3-connected and hypotraceable, with all remaining
degrees preserved.
\end{theorem}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
\foreach \i in {0,...,4}{
  \begin{scope}[xshift=27mm*\i]
  \draw[fill=black!4,rounded corners=3pt] (-.68,-.42) rectangle (.68,.42);
  \node at (0,0) {$X_{\i}$};
  \foreach \x in {-.68,.68} \foreach \y in {-.22,.22} \fill (\x,\y) circle(1.6pt);
  \end{scope}}
\foreach \i in {0,...,3} \foreach \y in {-.22,.22}
  \draw[line width=.8pt] (2.7*\i+.68,\y)--++(1.34,0);
\foreach \s in {-1,1}
  \draw[line width=.8pt,rounded corners=5pt] (-.68,.22*\s)--(-1.1,.22*\s)--(-1.1,.79*\s)
   --(11.9,.79*\s)--(11.9,.22*\s)--(11.48,.22*\s);
\foreach \x/\t/\u in {.95/c_0/d_0,1.75/a_1/b_1}{
\node[font=\small] at (\x,.47) {$\t$};
\node[font=\small] at (\x,-.47) {$\u$};}
\end{tikzpicture}
\end{center}
\fig{seams}{Each seam consists of two edges. The long edges return from $X_4$ to
$X_0$. Interchanging names within any neighbour pair changes the matching freely.}

\lead{Local conditions}
Write $X=H-\{x,y\}$, with left ports $a,b$ and right ports $c,d$. A cubic
vertex cannot be in a triangle in $H$. Delete a triangle neighbour. A spanning
cycle now uses the edge to the remaining triangle neighbour, where the
deleted vertex could be reinserted. In particular the four ports are distinct.
A \emph{through cover} is a spanning path from left to right or two disjoint
left-to-right paths together spanning the block. The block has the following properties.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\item a spanning path between the two ports on either chosen side,
\item no through cover,
\item a through cover after any one vertex of $X$ is deleted, using surviving ports.
\end{enumerate}
Remove the surviving root from a spanning cycle in $H-x$ or $H-y$ for (1).
A single through path closes via $xy$. Two through paths close by joining their
left ends via $x$ and their right ends via $y$. This proves (2). Removing both
roots from a spanning cycle in $H-v$ gives (3), with one path if $xy$ was
used and two otherwise. All three arguments reverse. Thus any block satisfying
(1)--(3) can be completed to a hypohamiltonian graph by restoring the roots.

\lead{Obstruction}
A spanning path would use at least four seams to connect the five blocks.
Read their names along the path, with repetitions. A change of name requires
a passage from side to side. In a block containing neither global end the
restriction consists of paths between distinct ports, since each port has
only one external edge. One such passage would give a through cover, as
the only possible second path also runs across. Consequently only the two
blocks containing ends, at most, can supply changes. Each connects just one
unordered pair of names. The graph on the used names with changes as edges
is connected with at most two distinct edges, so has at most three vertices.

\newpage
\lead{After a deletion}
A block \emph{caps} an adjacent side by using both seam edges and the path
in (1) between its facing ports. Two consecutive intact blocks can therefore
be covered by a cycle, using the two facing paths. At a specified port on
the free side of either block, remove one incident cycle edge. This leaves a
spanning path starting at that port.

Number the damaged block 0. If its cover is one path, attach opened pairs
$(4,3)$ and $(1,2)$ at the left and right ends. If it consists of two paths,
cap their left ends with block 4. The resulting path between the right ports
of 0 caps the left side of 1. Make a second cycle on 2 and 3. Open the two
cycles at the ends of one join between 1 and 2, then use this join. This
also accounts for lost ports, since a port deletion permits only the first case.

\lead{Connectivity}
Each input is 3-connected. Removing one vertex leaves a spanning cycle,
and removing one more leaves at least a spanning path. Thus intact blocks
are connected. If all losses, at most two, occur in one block, each surviving
component there contains a port by connectivity of the input after the losses.
All attach to the intact chain. With one loss in each of two blocks, each
residual component of either contains a port on \emph{each} side, by removing
the lost vertex and either root in its input. Adjacent damaged blocks thus
attach to the same intact chain. Nonadjacent ones link both intact chains.
This proves Theorem~\ref{five}. \hfill$\square$

\section{Recovery from the unlabelled graph}\label{inverse}
\begin{theorem}\label{unique}
With cubic inputs the output of Theorem~\ref{five} has cyclic edge-connectivity
four. Its partition into five blocks is unique among such representations,
even with unequal input orders. It determines the ordered input classes with
oriented root edges up to simultaneous rotation and reflection, reversing
the root directions on reflection.
\end{theorem}

\lead{Cuts in the inputs}
A cubic hypohamiltonian graph has no edge cut of size at most three with
at least two vertices on both sides. Indeed 3-connectivity gives edge-connectivity
at least three. In such a three-cut the edges are independent, since moving
a shared endpoint to the other shore would give a smaller cut. Delete an
endpoint of one cut edge. A spanning cycle has to cross on the other two
edges, giving a spanning path on the untouched shore between their ends.
Delete the opposite endpoint instead to get the complementary path.
Together these paths and the two edges form a forbidden spanning cycle.

\lead{Splitting a block}
Colour the shores of an output cut black and white. If a block splits,
write $t$ for its internal cut size and $r$ for its number of black ports.
Putting both roots first on one side and then on the other gives input
cut sizes $t+r$ and $t+4-r$. Both are at least three and at least one is
at least four, since there are four distinct ports. Thus $t\ge2$.
If $t=2$, the left pair cannot have one colour and the right pair the
other. Placing each root with its pair would give a nontrivial three-cut
including the root edge.

\newpage
\lead{Small cuts}
At size at most three, at most one block splits. A change between intact
blocks costs two more edges, and in the absence of splits a nonconstant
colouring requires two changes. Thus all intact blocks have the same colour.
Putting both roots in that colour in the split input gives exactly the
output cut size, so only a singleton is separated. Conversely the boundary
of any whole block has size four and both shores contain cycles. A nonempty
induced forest on $s$ vertices in a cubic graph has boundary at least $s+2$,
and both shores have more than two vertices. This proves the connectivity
claim. Vertex connectivity is exactly three by cubicity.

\lead{Four-cut classification}
Suppose each shore has at least three vertices. If two blocks split, both
have $t=2$ and no seam is cut. For nonadjacent splits each split block has
intact neighbours. Different neighbour colours force the forbidden separation
of the pairs. Equal colours leave a nonempty shore inside the block with no
ports and input boundary two.

For adjacent splits the remaining three blocks form a monochromatic chain,
say white. Each split block has both far ports white. It must have a black
port on the shared seam, since otherwise the black vertices there have
input boundary two. It cannot have two black ports, by the separation
test. With one black port the black shore in that input, with both roots
white, has boundary three. It is a singleton. There are therefore just
two black vertices in the output, contrary to hypothesis.

For one split a change within the chain of four intact blocks would exhaust
the two remaining cut edges and again separate the pairs at $t=2$.
Thus one shore lies in a single block. With no splits the two shores
are complementary intervals of whole blocks. This exhausts the cuts.

\lead{A competing block}
Let $Y$ be any block in a second representation. Its boundary meets the
classification above. Suppose $Y$ contains three consecutive whole old
blocks. Complete $Y$ with its new roots and delete one of them. On a
spanning cycle in this deletion, every old block of the triple has its
external incidences at old ports, including any now going to a new root.
Its restriction is a cover by port paths. By (2) every used side is
paired locally, whether one side or both are used. The middle block must
use a seam. The two local paths on its two ends and the seam edges close
a cycle missing at least the third block. This is impossible.

Nor can $Y$ consist of exactly two consecutive old blocks. In a spanning
path between outer ports, endpoints at opposite extremes force one seam
edge by parity, giving a through path in each block. Ends at the same
extreme force both edges. At that extreme a local pairing of the outer
ends would already finish the path without visiting the other block.
Hence two through paths are necessary there. Both conclusions contradict
(2), so $Y$ could not satisfy (1).

If the complement of $Y$ lay in one old block, $Y$ would contain four
consecutive ones. It follows that each new block lies in an old block.
The two partitions into five nonempty sets coincide. Adjacency now gives
the cyclic order up to the ten symmetries of the pentagon. Each neighbour
identifies a port pair. Add one root on each pair and join them, in the
chosen orientation. This proves Theorem~\ref{unique}. \hfill$\square$

\newpage
\begin{corollary}\label{direct}
If $h(m,g)$ counts cubic hypohamiltonian classes at exact girth $g$, then
\[
 T(N,g)\ \ge\ \frac1{10}
 \sum_{m_0+\cdots+m_4=N+10}\ \prod_{i=0}^4 h(m_i,g).
\]
\end{corollary}
\begin{proof}
Fix a shortest cycle in an input. It is chordless, so there are vertices
outside it. If there were no edge entirely outside, an outside vertex
would have three neighbours on the cycle. Two are at cyclic distance at
most $\lfloor g/3\rfloor$, giving a shorter cycle for $g\ge4$. Choose an edge
entirely outside as root edge. In the punctured graph all port distances
are at least $g-3$ by closing through the roots. A cycle using joins
uses at least two internal visits and as many joins, costing at least
$2g-4\ge g$. One surviving shortest cycle suffices for equality. Fix the
choices for each ordered tuple and apply Theorem~\ref{unique}.
\end{proof}
This recovers even the unordered multiset of input classes without loss.
Using five balanced orders and \cite[Theorem~1]{count} gives the two general
estimates at $C>160/9$ and $C>40/9$. We improve both by changing which pieces go into a block.

\section{Two wings and a middle}\label{composite}
A \emph{piece} is a connected balanced bipartite graph with ports $0,1$ of
colour zero and $2,3$ of colour one. The ports have degree two and all
other vertices degree three. We require spanning paths between all
opposite-colour port pairs, at least two different pairings of the four
ports by two disjoint paths covering the piece, and after any deletion a
spanning path between the ports of the opposite colour to the loss.
A \emph{flexible} piece as in \cite[\S1]{cubic} and \cite[\S2]{count}
has in particular $01\mid23$ and $02\mid13$. Here $ij$ denotes the pair
of ports $i,j$.

A wing has two outer terminals $o_0,o_1$ and two inner terminals $i_0,i_1$,
of degree two, and other vertices of degree three. Call the subscripts rows.
Require the following properties.
\begin{enumerate}\setlength{\parskip}{0pt}\setlength{\itemsep}{2pt}
\item A spanning path from an outer to an inner terminal exists exactly
when the rows differ. A two-path cover with all four terminals as ends
must pair the outer ends together.
\item After a deletion we can join some $o_r$ to $i_r$ by a spanning path,
or cover by two outer-to-inner paths. For the second option the opposite
intact wing must also admit a spanning $i_0i_1$ path.
\end{enumerate}
Put a middle $S$ between wings $A,B$. Give each end of $S$ a port of
each colour and join $i_r$ to the facing port of colour $r$. For an ordinary
piece use $(0,2)$ at $A$ and $(1,3)$ at $B$. It suffices that $S$ be
balanced bipartite with the opposite-colour spanning paths across its ends,
the stated deletion paths and a two-path cover across the ends. At most
one pairing fails to run across. We also allow an edge as $S$, using each
vertex at both ends. The two singleton paths then give the cover.

\newpage
Write $A_r,B_r$ for the outer terminals. Use the diagonal sides
\[
                 L=(A_0,B_1),\qquad R=(A_1,B_0).
\]
\begin{lemma}\label{combine}
The composite is a block satisfying (1)--(3) of \sect{join}.
\end{lemma}
\begin{proof}
With a spanning path ending once in each wing, parity forces exactly one
attachment to the middle from each wing. The path changes row in each
wing and in the balanced middle. Thus it pairs $A_0B_1$ or $A_1B_0$,
and both are possible. Both ends in one wing would require both middle
links there. The local pairing would isolate the outer ends together.
In a cover with all four outer ends each wing uses zero or two middle
links, so each pairs its own outer ends. The middle would be missed.

A single-path wing deletion preserves row there, producing $A_rB_r$.
A middle deletion preserves row in the middle with the same result.
For a two-path wing deletion connect the two inner ends through the two
middle paths and the opposite inner spanning path. The resulting path
joins the two outer ends of the damaged wing. Each outcome meets both sides.
\end{proof}

\lead{A short wing}
Take adjacent centres with one outer and one inner leaf each. The leaves
are the terminals. Join them to one piece as in Figure~\ref{wing}.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round]
\foreach \x/\t/\a/\b/\c/\d in {0/A/0/2/3/1,8/B/2/0/1/3}{
\begin{scope}[xshift=\x cm]
\draw (1.775,-1.1)--(1.775,1.1);
\draw[fill=black!5,rounded corners=3pt] (0,-.42) rectangle (3.55,.42);
\draw[densely dashed] (1.775,-.42)--(1.775,.42);
\node at (1.1,0) {piece};\node at (2.42,0) {$\t$};
\foreach \s/\p/\q in {1/\a/\b,-1/\c/\d}{
\draw (.33,\s*1.1)--(3.22,\s*1.1);
\draw (.33,\s*1.1)--(.33,.42*\s) (3.22,\s*1.1)--(3.22,.42*\s);
\foreach \xx in {.33,1.775,3.22} \fill (\xx,1.1*\s) circle(1.8pt);
\node at (.33,.20*\s) {$\p$};\node at (3.22,.20*\s) {$\q$};
}
\end{scope}}
\draw[fill=black!5,rounded corners=3pt] (5,-1.38) rectangle (6.55,1.38);
\node at (5.775,0) {$S$};
\foreach \s/\r/\p/\q in {1/0/0/1,-1/1/2/3}{
\draw (3.22,1.1*\s)--(5,1.1*\s) (6.55,1.1*\s)--(8.33,1.1*\s);
\node at (5.25,1.1*\s) {$\p$};\node at (6.30,1.1*\s) {$\q$};
\node[left] at (.33,1.1*\s) {$A_{\r}$};\node[right] at (11.22,1.1*\s) {$B_{\r}$};
\node at (3.64,1.1*\s+.22) {$i_{\r}$};\node at (7.91,1.1*\s+.22) {$i_{\r}$};}
\draw[line width=1.5pt] (.33,.42)--(.33,1.1)--(3.22,1.1)--(3.22,.42);
\end{tikzpicture}
\end{center}
\fig{wing}{Two short wings, with the right wing reflected. Numbers are port
indices. The heavy path closes $02$ in four edges. Each dashed part of a centre
edge passes behind the piece without touching it.}

\medskip
Summing degrees in the two colours forces equal numbers of attachments of
each colour in an intact cover. With four terminal ends the centre edge
is needed, since otherwise all leaves use their centres and miss the piece.
One leaf per row then uses the piece. Opposite colours put them in one
column, leaving the other column paired via the centres. With two ends
and the centre edge present, one leaf per row omits its centre, and both
such leaves must be ends. Without the centre edge two ends in the same
row would isolate that row.

For any opposite-row ends take all four attachments and the centre edge.
Omit the centre links to the ends. The two remaining leaves are already
connected, so choose a pairing avoiding that pair. The same rule after a
centre loss uses the ends in its row and connects the other row through
its centre. After a leaf loss take ends in the other row, use the two
attachments of the surviving full column and route the other column via
the centres. After a loss inside the piece, its deletion path joins one
diagonal. Connect the other via the centres. Both paths cross columns.

\newpage
\section{A bipartite wing}\label{bip}
We use the Ellingham--Horton graph \cite{eh} with two edges removed,
in the notation of Jooken \cite[Fig.~1, Lemmas~3--4]{jooken}. The
change needed here is to replace matched vertex pairs by pieces. This
both keeps the degrees cubic and supplies paths after deletions that the
unexpanded graph cannot handle.

Put $u_j=j$, $v_j=6+j$, $w_j=12+j$ for $0\le j<6$. In two six-cycles
on the $u$'s and $v$'s replace $u_0u_1,v_0v_1$ by $u_0v_1,v_0u_1$.
Add $w_ju_j,w_jv_j$ for all $j$ and $w_2w_5$. This description already
omits $w_0w_1,w_3w_4$. Set
\[
  (o_0,o_1)=(15,16),\qquad(i_0,i_1)=(13,12).
\]
One colour class is $0,2,4,6,8,10,13,15,17$. Thus row zero is in one
class, row one in the other. Mark any subset containing $e_0$ of the
following matching, listed in order from $e_0$ to $e_4$,
\[
             (0,7),\quad (1,6),\quad (3,4),\quad (9,10),\quad (14,17).
\]
At a mark remove the two endpoints. Link the two remaining neighbours of
the first, in increasing order, to ports $0,1$ of a new piece, and those of
the second to $2,3$. No such neighbour is a marked endpoint. The two colour
classes of the piece take the places of the two removed labels. This
preserves bipartiteness and balance.

\lead{Projection and lifting}
For paths with all ends at wing terminals an intact piece uses equally
many attachments of each colour, hence one or two of each if it is
visited. Return to the original two labels and select their used external
incidences. Select the marked edge just when there is one of each colour.
Both labels have degree two. A deletion in a piece is represented by
deleting the label of its colour. The other label uses both its external
edges and is realised by the deletion path.

For a single spanning path it suffices to select edges with degree one
at the requested ends and two elsewhere on the remaining labels, connected
\emph{after adjoining all surviving marks}. Fill in the pieces. We have a
path and possibly some circuits. If disconnected, two components must
meet in a piece with four attachments, since contracting each intact
marked pair gives a connected selection. Switch to a different available
pairing there. This joins those components and can be repeated until
only the path remains.

\lead{Positive requests}
The 25 edges above in lexicographic order of their sorted endpoints give
the numbering from zero in \texttt{Wing.lean}. Its first three lists omit
edges to produce ends $(15,12),(16,13),(13,12)$. The next eighteen lists
in vertex order omit the deleted star as well and give ends $(16,12)$ for
a loss in the displayed class, $(15,13)$ otherwise. The finite check counts
degrees and propagates reachability from the first end. Adjoining just
$e_0$ when it survives suffices for connectivity in all 21 rows. This
proves the positive assertions by lifting. Balance excludes intact
same-row spanning paths.

\newpage
\lead{Excluding two paths across}
Such a cover would become a connected circuit on closing the outer pair
and the inner pair. Its projection must therefore be connected after
adding those closures and all five marks, including even the ones we
did not expand. Before these additions every nonterminal has selected
degree two and each terminal degree one. Thus the omitted edges are a
perfect matching. There are 20 possibilities. A reproducible enumeration
is to take the displayed colour class in order and at each vertex choose
an unused neighbour for its mate. For each leaf of this search,
\texttt{Wing.lean} checks a nonconstant bit mask constant on every edge
of the augmented selection. Here is also a direct exclusion.

Contract the five marks in order to $A_0,A_1,B_0,B_1,C$. Call the other
nonterminals positions. Each has one neighbour in each of $A,B,C$.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
& First column & Second column\\
\midrule
First row & $u_2:\ A_1,B_0,C$ & $v_2:\ A_0,B_1,C$\\
Second row & $u_5:\ A_0,B_0,C$ & $v_5:\ A_1,B_1,C$\\
\bottomrule
\end{tabular}
\end{center}
Both inner terminals see both $A$-members, and both outer terminals see
both $B$-members. If the two terminals of a group choose the same member,
it must use both its position edges, since otherwise it is isolated with
those terminals. The other member needs both its position edges too.
If they choose different members, each uses one position edge. Indeed
each original endpoint of the mark has one terminal and one position
neighbour, and the mark must now be selected. The position edges come
from the endpoints opposite the chosen terminals and hence hit different
rows. Thus a group selects four positions or two, the latter in a single
column for $A$ and on a diagonal for $B$.

The positions supply eight incidences and $C$ needs at least two. If
both groups take two, their column and diagonal intersect. A position
missed by both has only one remaining edge. If $A$ takes four and $B$
two, the diagonal selected by $B$ lies entirely at one $A$-member. Its
complement lies at the other and connects only to $C$, using up both
incidences of $C$. The latter diagonal, its $A$-member and $C$ are cut
off, together with the closed inner pair if attached there. Interchange
columns and diagonals if $B$ takes four. This proves the exclusion.

\lead{Bipartite joins}
Use both wings with the same colour on row zero. Give the middle the
opposite global colouring at its row-zero attachments. At each seam
match wing $A$ to $A$ and $B$ to $B$. The diagonal convention makes
all joins go between opposite colours. Thus the whole graph is bipartite.
The two auxiliary roots used to prove the block properties never enter
the output.

\lead{Why expansion matters}
For the bare wing, losses at 14 and 17 fail the indicated requests.
The enumeration in \texttt{local.py} tests actual connectivity before
restoring any mark in these cases. A restored edge in a connectivity
test represents the freedom to switch a pairing inside a piece.

\newpage
\section{Where a shortest cycle can run}\label{layout}
In the table, $q$ counts pieces and $u$ counts all other vertices of
a block. The mark indices apply in each wing. A short block here uses
a piece as middle.
\begin{center}
\begin{tabular}{@{}llcrr@{}}
\toprule
Block & Marks & Middle & $q$ & $u$\\
\midrule
Short & double stars & piece &3&12\\
Small bipartite & $0$ & edge &2&34\\
Three marks & $0,2,4$ & piece &7&24\\
Four marks & $0,1,2,3$ & edge &8&22\\
Punctured assembly & \multicolumn{2}{l}{one centre pair removed} &4&10\\
\bottomrule
\end{tabular}
\end{center}
For the last row use the hypohamiltonian assembly of
\cite[Lemma~3]{cubic} or \cite[Lemma~3]{count}. Take four flexible pieces
$D_0,D_1,B_0,B_1$. In half $h\in\{0,1\}$ of the assembly use a double star
whose leaf $(r,c)$ at centre $r$ attaches to $D_h$ and $B_c$ at ports
\[
 r+2(r\xor c\xor(1-h)),\qquad (1-c)h+cr+2(r\xor hc)
\]
respectively, with $\xor$ denoting addition modulo two. Delete the adjacent
centres of half zero, grouping the four exposed leaves by row.
Theorem~\ref{five} applies to this puncture directly.

\lead{Two mixed arrangements}
Delete the interiors, meaning all vertices of the $q$ pieces, and examine
the remaining graph. In a short block the two outer leaves in each wing
are joined by a three-edge path with two pendant leaves. In the puncture
the exposed leaves are isolated. Thus four short blocks and one puncture
leave a forest for any seam matchings. In a three-mark wing what remains
is an isolated $u_5$ and a tree, with three-edge paths between the two
outer and between the two inner terminals. In a four-mark wing it is
a double star centred at $w_2,w_5$ and four isolated terminals. Its middle
edge reconnects only the inner terminals. Four three-mark blocks and one
four-mark block therefore also leave a forest. Their totals are
\[
\begin{array}{c|rrr}
 &q&u&u+4q\\ \hline
 \text{general}&16&58&122\\
 \text{bipartite}&36&118&262
\end{array}
\]
In either arrangement each piece meets four distinct pairwise nonadjacent
outside vertices. For the double stars and puncture these are leaves,
possibly of different stars. For the marked wings the four neighbours
can be read at the two ends of each mark, and the middle piece meets
the four inner terminals. No seam adds an adjacency within any such
set. Thus a single visit to a piece needs at least four outside edges
to return, counting the two attachments.

\lead{Girth test}
For $g\ge6$ give every piece girth at least $g$ and port distances at least
$g-4$. Counting maximal visits, even to the same piece, two or more cost
at least $2(g-4)+4\ge g$. One visit costs at least $g$ by the return
bound. An internal $g$-cycle suffices for equality. For odd $g$ put a
$02$ path of length $g-4$ in the first short wing and close it along
the heavy path in Figure~\ref{wing}.

\newpage
\section{Orders and prescribed cycles}\label{orders}
Here we check explicitly the interfaces to \cite[\S\S3--5]{cubic} and
\cite[\S\S3--4, 9--10, 12--13]{count}. For $g\ge6$ write
$G=2\lfloor g/2\rfloor$. In a root layer in cyclic order
$L_i,R_i,L_{i+1},R_{i+1},\ldots$ prescribe links from $L_0,L_e$ to
$R_0,R_d$ of the next layer. In an ordinary next layer $e=1$ and
$d=(G-4)/2$. For a padded next layer ($G\ge8$), two subdivisions on
each $R_i L_{i+1}$ give
\[
 e=\begin{cases}1&4\mid G,\\2&4\nmid G,\end{cases}
 \qquad d=(G-2-2e)/4.
\]
The short arcs and links have total length $G$. Complementary arcs are
longer than the safety threshold, and the cited completions make no
new cycle below that threshold. For even $g$ delete $L_a,R_a$ at $a=2$
in the ordinary case or $3$ in the padded case, preserving the cycle.
For odd $g$ delete $L_0,R_0$, breaking the only cycle shorter than $g$.
What remains from $p_0=L_1$ to $p_2=R_0$ in the next layer has length
\[
       2(e-1)+1+
       \begin{cases}2d&\text{ordinary},\\4d&\text{padded}\end{cases}
       =G-3=g-4.
\]
In particular the extra two root edges when $e=2$ survive. Closing
any port path through the removed pair proves the lower bound $G-3$
on every port distance. These are precisely the data needed in \sect{layout}. Figure~\ref{odd} illustrates the case $e=2$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round]
\draw[line width=1pt] (0,0)--(9.6,0);
\draw[dashed,line width=.8pt] (0,0)--(0,.84)--(4.8,.84)--(9.6,.84)--(9.6,0);
\foreach \x/\lab in {0/L_1,1.1/R_1,2.2/L_2,4.4/R_1',5.7/L_1',7/r_0',8.3/l_0',9.6/R_0'}{
 \fill (\x,0) circle(1.8pt);\node[below] at (\x,-.04) {$\lab$};}
\foreach \x/\lab in {0/o_0,4.8/\text{centre},9.6/i_0}{
 \draw[fill=white] (\x,.84) circle(2pt);\node[above] at (\x,.86) {$\lab$};}
\node at (3.30,.28) {link};
\node[left] at (-.15,0) {$p_0$};
\node[right] at (9.75,0) {$p_2$};
\end{tikzpicture}
\end{center}
\fig{odd}{Padded planting at $g=11$. Primes denote the next layer.
The seven solid edges survive deletion of $L_0,R_0$. Four dashed edges
close the cycle in the short wing.}

\lead{Four and five}
Start at girth eight. Make $r=6-g$ additions in just one piece, in a
short wing for five, as in \cite[\S5]{cubic} and \cite[\S4]{count}.
For current ports take $u=p_0,w=p_1$ and $(v,z)=(p_3,p_2)$ on the
first step, $(p_2,p_3)$ on the second. Add the path $vxyu$ with new
vertices $x,y$ and use ports $(x,w,y,z)$. The cited extensions of
paths preserve flexibility. In particular $uz\mid wv$ supplies $xw\mid yz$,
and $uw\mid vz$ supplies $xz\mid wy$, giving the extra pairing required
on the second step. The first $xy$ closes through row zero to make a
pentagon. An internal cycle using the new path costs at least $3+5$.
The second addition makes a square. Bipartiteness inside the pieces,
positive port distances and the outside forest now give the lower bounds.

\lead{Proof of Theorem~\ref{exist}}
Use the mixed arrangements with $(q,u)$ as above and put $r=0$ for
$g\ge6$. Let $h=\max(g,8)$, $M=1024\cdot2^h$ and $t=\lceil130L\rceil$.
Use $q-1$ ordinary rings of length $t$ and one of length $t+1$.
At every width $M\le w\le N$ the sufficient length in \cite[\S4]{cubic}
is $3(1+\lceil60\ln w\rceil)+3\le t$ since $180\ln2<125$.
The safe completion there allows the two prescribed edges and protects
every subsequent choice at threshold $h$, also when $g=6,7$.
The two universal strips give flexibility by \cite[Lemma~4]{cubic}.

\newpage
Each ring of length $t_j$ contributes $2w_jt_j-2$ vertices before the
small-girth additions. Begin at width $M$. The remainder in half-orders is
\[
       R=N/2-u/2+q-r-M(qt+1).
\]
The hypothesis gives $M\le N/(16384L)$, also for $g<8$ by monotonicity
of $N/L$ from $2^{64}$. Hence $M(qt+1)\le 4717N/16384$ since
$t\le131L$, $q\le36$. Thus $R>N/7>t^2$ by monotonicity of $2^L/L^2$
from 64. Take $b=R\bmod t$ and $a=(R-b(t+1))/t$. Both are nonnegative
integers. Increase one width of length $t$ by $a$ and the width of length
$t+1$ by $b$. The widths are below $N$ and give the exact order.
Theorems~\ref{five} and~\ref{unique} and the girth test finish the proof.
\hfill$\square$

\lead{Regrouping four-piece assemblies}
For the rest of the paper let $Q=4$ for $T$ and $Q=9$ for $T_b$.
The mixed arrangements have $q=4Q$ and $u=12Q+10$. Put
\[
                 m=2\left\lfloor\frac{N-10}{2Q}\right\rfloor.
\]
Distribute $N-10$ as $Q$ even orders $m_i$ equal to $m$ or $m+2$.
At each order take the \emph{particular construction} in the indicated
proof of \cnt. Remove its twelve tree vertices. Distribute its four
pieces among the new slots in a fixed order, preserving the port names.
At odd girth send a distinguished $02$ path from the first assembly to
the first short wing. Extra such paths are harmless. The new total is
\[
                 \sum_{i=1}^Q(m_i-12)+(12Q+10)=N.
\]
Here the source sum is $N-10$. The sum $N+10$ of Corollary~\ref{direct}
applies when puncturing five whole graphs.

\begin{theorem}\label{explicit}
The chosen count is positive if any one of the following lines holds.
\begin{align*}
 &m\ge 2^{64},\qquad m\ge 4\cdot 2^H,\\
 &\log_2 m\ge 2^{27},\qquad m\ge 2^H,\\
 &0<\eta\le 1/8,\qquad \log_2 m\ge 2^{21}/\eta^2,\qquad
                  m\ge (8/9)(1+\eta)2^H\quad\text{for some }\eta .
\end{align*}
\end{theorem}
\begin{proof}
For $g=4,5$ Theorem~\ref{exist} suffices. Otherwise the first line uses
\cite[Theorem~2(i), \S13]{count}, the third uses
\cite[Theorem~2(ii), \S12]{count}, and the second takes $\eta=1/8$.
Every $m_i$ satisfies the same inequalities. The first construction has
ordinary links at six and seven and the padded prescription thereafter.
The second has an ordinary next layer even though it uses padding
elsewhere. In both constructions the four pieces are flexible by
\cite[Lemmas~4 and~11]{count}. The cycle and distance calculations above
therefore apply before and after regrouping.
\end{proof}
In particular the first line holds for $N\ge10+Q\max(2^{64},4\cdot2^H)$.
For each fixed $C>8Q/9$, the third line holds eventually for $N\ge C2^H$
by choosing $\eta$ with $(8/9)(1+\eta)<C/Q$.

\newpage
\section{Counting the outputs}\label{counting}
\begin{proof}[Proof of Theorem~\ref{counts}]
For the first row fix $C>8q/9$ and choose $8/9<\alpha<C/q$.
Fill the $q$ slots independently at even final sizes $s_j$ differing
by at most two and summing to $N-u$. For $g\ge6$ we have
$s_j\ge N/q-O(1)\ge\alpha 2^H$ for all sufficiently large $N\ge C2^H$.
By \cite[Corollary~10, \S9]{count}, the logarithm of the number of
nonisomorphic flexible pieces in slot $j$ is at least
\[
                    (s_j/2)\log s_j-O_\alpha(s_j).
\]
The corollary specifies the exact internal girth for even $g$ and the
$02$ path for odd $g$, as well as all port distances and the internal
lower bound. Fix an eligible port assignment per class. For four and
five apply the same corollary at eight, reducing one initial size by
$2r$ before making the additions of \sect{orders}. This bounded change
costs $O(\log N)$ in the main term.

\lead{Multiplicity}
In a fixed representative of an output mark in order the $u$ outside
vertices and the four ports of each slot. Removing the outside vertices
leaves the pieces as connected components, since there are no direct
edges between pieces. The marks give the slot order and port names.
For the small targets mark also the added vertices in order and the
original four ports of the changed piece. Removing the additions
recovers that input too. Thus a record determines the tuple of input
classes. There are at most $N^{122}$ or $N^{262}$ records respectively,
times at most $N^8$ for the additions. The logarithm of this cost is
$O(\log N)$. Since all $s_j=N/q+O(1)$ the sum gives the required lower
bound. Pairing the $3N$ labelled half-edges gives at most $(3N)^{3N/2}$
labelled graphs. A connected cubic graph has at most $N6^N$
automorphisms, by choosing a root image and local neighbour permutations
along a spanning tree. Dividing by at least $N!/(N6^N)$ labellings
per class gives the upper bound.

\lead{Wider range}
Take $C>8Q/9$. The bounded targets four and five are already covered
by the first construction for sufficiently large $N$ at fixed $g$.
Choose $8/9<c<C/Q$ and then $0<\eta\le1/8$ with $(8/9)(1+\eta)<c$.
Uniformly for large $N$ each $m_i\ge c2^H$. We use the family actually
counted in \cite[Theorem~1, second estimate, \S12]{count}.
In particular this is the version with the preliminary separation
of the tag, recomputing the compatibility digraph after displacement.
The incoming weight bound there is $1+R_*^2$, where $R_*$ is the bound
on exchange length. The log factorial loss applies to the ordinary
pools, of total size $m_i/4+O_\eta(m_i/\log\log m_i)$.
The jump pools have linear size. With $F(x)=\log\log x+\log\log\log x$
the resulting log count per group is at least
\[
          (m_i/2)\log m_i-(m_i/4)F(m_i)-O_c(m_i).
\]

\newpage
Choose one ordered four-piece presentation of each counted source class.
The same record now recovers the four pieces in each group and their
port designations. Reattaching the two labelled trees by the rule in
\sect{layout} recovers the original tuple of source classes. This use of
the constructed family is essential. A count of arbitrary hypohamiltonian
graphs alone would not justify the regrouping.

Since $m_i=N/Q+O(1)$ and $\sum m_i=N-10$,
\[
 \sum_i (m_i/2)\log m_i=(N/2)\log N+O(N),\qquad
 \sum_i (m_i/4)F(m_i)=(N/4)F(N)+O(N).
\]
The polynomial multiplicity again costs $O(\log N)$ in the logarithm.
Substituting $Q=4,9$ proves the second row.
\end{proof}

\section{Finite starting orders}\label{finite}
The table gives sufficient starts for \emph{every even order} in each
column. All intervals in this section proceed in steps of two. An entry
in the last column is an additional order for $T$. We make no assertion
of minimality.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
Girth & $T$ from & $T_b$ from & Additional orders\\
\midrule
4 & 54 & 210 & \\
5 & 56 & & 40, 48, 50, 52\\
6 & 130 & 310 &\\
7 & 200 & & 130\\
8 & 480 & 1100 &\\
9 & 1080 & &\\
10 & 1080 & 2500 &\\
11 & 1994 & &1958--1968\\
12 & 1956 & 4460 &1920--1930\\
\bottomrule
\end{tabular}
\end{center}
Write $P_s$ for a catalogue piece of order $s$. The accompanying
\texttt{local.py} checks 30 pieces, including two specially named ones,
by reading 3,316 path systems. It checks degrees, balance, port colours,
girth, distances, all spanning and deletion requests and the distinct
pairings. For the small hypohamiltonian inputs \texttt{seeds.py} reads
seven graph6 records drawn from \cite{hog} and builds the flower snarks
$J_7,J_9$. It tests non-Hamiltonicity and every deletion by enumerating
perfect matchings on the vertices of excess degree one over two. A
connected complement is exactly a spanning cycle. We use individual
witnesses only. See \cite[Table~6]{gz} for the small-order context.

\lead{Insertion lemma}
Inside a growing piece remove adjacent nonports $x,y$. Such an edge exists
at order at least 14, since otherwise all $3(s-4)$ incidences at nonports
would have to go to the four ports. Insert a piece with the pairing
$01\mid23$, attaching by colour as in \sect{bip}. This preserves the
old port labels, balance and degrees. The order increases by the inserted
order minus two.

\newpage
In any required old path system replace a traversal of $xy$ by a spanning
path between opposite colours. If both vertices are present but $xy$
is unused, replace their two passages separately by $01\mid23$. This
preserves the old pairing even in a two-path request. After deletion of
an old neighbour its marked neighbour must use $xy$ by degree. For a
deletion in the inserted piece use the old request deleting the label
of the same colour. Replace the surviving label by the new deletion path.

Use $P_{14},P_{28},P_{68},P_{124}$ at respective even girths $h=6,8,10,12$.
Each has the required pairing and minimum port distance at least $h-3$.
A passage between old neighbours costs at least $h-1$ in place of at
most three edges, so projecting to a walk shows old port distances
cannot decrease. A cycle using one passage needs at least one more
edge because the four neighbours are distinct by bipartiteness and
simplicity. Two passages already cost at least $h$. A cycle avoiding
all new vertices survives only if present before. The inserted piece
itself supplies girth $h$. Keep any required odd witness elsewhere.
These arguments iterate, including inside a previously grown piece.

\lead{Four}
Take four Petersen punctures and a short block with wing pieces $P_4$
(squares). For the middle use the ladder on $x_i,y_i$, $1\le i\le t$,
with $x_i y_j$ for $|i-j|\le1$, as in \cite[\S2.4]{jooken}. The end
columns are the ports. Successive pairs $x_i,y_i$ give a spanning path,
as does interchanging the letters. After deleting $x_i$ take the pairs
before column $i$, then $y_i$, then pairs in swapped order. Interchange
letters for loss of $y_i$. Alternating the letters along the columns
gives two disjoint paths across. This includes $t=1$. The order is
$52+2t$. For bipartite examples use five small bipartite blocks with
squares, varying one middle in the same way, giving $208+2t$.
The completions are triangle-free, and seam crossings need at least
two internal visits and two joins.

\lead{Five}
Use punctures of girth-five inputs of orders $10,18,20,22,26$. Their
increments over the Petersen puncture are $0,8,10,12,16$. Keeping at
least one Petersen pentagon gives $40,48,50,52$ and $56$--$72$.
From 74 use four Petersen punctures and one short block with edge middle
and wing pieces chosen from $P_{14},P_{16},P_{18}$. This gives increments
$0$--$8$, and changing one Petersen input to order 20 gives 10.
Grow one wing by 12 repeatedly.

\lead{Six}
Use the order-28 girth-seven input and girth-six inputs of orders 30
and 36. Increments $0,2,8$ over 26 per puncture give $132$--$144$,
retaining a hexagon in one input. At 130 use $J_7$ in one position.
From 146 use four order-28 inputs and the preceding short block,
with one possible 30 in place of 28. The increments cover $0$--$10$.
The middle edge closes via the two inner leaves and their three-edge
connection in a wing, giving a hexagon. In both short-block constructions
the wing distances are at least two, one-visit returns cost at least four,
and the exterior inside the block has girth six. Outer terminals are
at distance at least three, since they neither touch nor share a neighbour.
Cycles crossing seams thus meet the required lower bound.

\newpage
For the bipartite case use five small bipartite blocks with ten independent
choices of $P_{14},P_{16},P_{18}$. The exterior has girth six and every
one-visit return costs at least five. The base is $170+10\cdot14=310$.
Both families grow by 12.

\lead{Seven}
Five punctures of the girth-seven seed give 130. From 200 use four such punctures, keeping
a heptagon, and one short block with three independent choices of
$P_{28},P_{30},P_{32},P_{34},P_{36}$. The last piece comes from removing
edges $0$--$1$ and $6$--$14$ from the 36-vertex graph in the catalogue
search of \cite{cubic}. Its same-colour distances are at least two,
opposite-colour distances at least five. All other choices have distances
at least three. Only the same-row wing pairs $02,13$ return in four
edges. The others require at least five. Two visits cost at least eight,
and a crossing between blocks costs at least $3+4+2$. The increments
$0$--$24$ give every even residue modulo 26. Insert $P_{28}$ repeatedly.

\lead{Eight to twelve}
Use five short blocks with one seam interchanging the wings, or five
three-mark blocks with no interchange for the bipartite case. The
exterior cycles have lengths 40 in the first case and 20 twice in the
second. Indeed the outer terminals in each wing have a three-edge
connection and the transposition joins two circuits into one. Use the
following choices at $h=H$. A wide piece has minimum port distance
at least $h-3$. The growth column gives the increment.
\begin{center}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}clrr@{}}
\toprule
$h$ & Wide orders & Extra & Growth\\
\midrule
8 & 28, 32, 34 & 30 & 26\\
10 & 68, 76, 78, 88, 90, 94 & 70 & 66\\
12 & 124, 160, 166, 178, 180, 184, 188, 190, 196, 202, 208 & 126 & 122\\
\bottomrule
\end{tabular*}
\end{center}
At nine or eleven put the special piece of order 68 or 162, respectively,
in the first short wing. It has girth $h$ and minimum distance $g-4$
at $02$. The four-edge return gives equality. At even targets retain
an internal $h$-cycle. The pieces for $h=8$ come from \cite[\S2]{cubic}.
The 21 pieces for $h=10,12$ come from the finite catalogue described
in the supplement, including the two special pieces.

The extra pieces have $02,13$ distances at least $h-1$, same-colour
distances at least $4,6,6$ respectively, and overall minima at least
$3,5,5$. In short blocks allow 30 and 70 everywhere. Only $02,13$ in
a wing return in four edges. Allow 126 only in a middle, where $02,13$
return in five edges and every other return costs at least 23. In
three-mark blocks require wide pieces at $e_4$ and allow the extra size
elsewhere. In those other slots the exterior costs at least five for
$02,13$, seven for $03,12$ and eight for same-colour pairs. These
distances follow by deleting all pieces and measuring between attachment
neighbours, adding two. The full lists are computed in \texttt{local.py}.
Multiple visits cost at least twice the overall minimum plus four,
enough in each row.

\newpage
\lead{Order calculation}
Start with the smallest order at each slot, including any special
piece, and add 60 or 120 exterior vertices. Reserve one wide slot of
minimum order $s_0$ for growth, away from any odd witness. Starting
from the singleton total, replace the current set $U$ at each variable
slot by $\{u+s-s_0:u\in U,\ s\text{ allowed there}\}$. The following
are the first runs of $(s_0-2)/2$ consecutive even orders, with the
right endpoint excluded. The column headed \emph{Extra} counts variable
slots admitting the extra size.
\begin{center}
\begin{tabular}{@{}llrrrl@{}}
\toprule
Blocks & $g$ & Minimum & Variable & Extra & Run\\
\midrule
Short & 8 & 480 &14&14& $[480,506)$\\
 &9 &1080&13&13& $[1080,1146)$\\
 &10&1080&14&14& $[1080,1146)$\\
 &11&1958&13&5& $[1994,2116)$\\
 &12&1920&14&5& $[1956,2078)$\\
\midrule
Three marks &8&1100&34&25& $[1100,1126)$\\
 &10&2500&34&25& $[2500,2566)$\\
 &12&4460&34&25& $[4460,4582)$\\
\bottomrule
\end{tabular}
\end{center}
In the last three rows reserve a slot at $e_4$. For short blocks at
eleven and twelve the five middle positions also give increments
$0$--$10$ from the minimum. The recurrence is checked by \texttt{local.py}.
Each full run supplies all even residues for insertion, proving the table
in \sect{finite}.

\section{Certificates and scope}\label{checks}
The four compressed certificates contain all edges, a proposed partition
and one path per deletion. The checker reconstructs the colour classes
of each proposed wing piece from the edges. In each wing it projects to two
labels per piece as in \sect{bip}, checking the local degrees and testing
the forbidden same-row and four-terminal requests by complementary
matchings. The four-terminal test closes \emph{both} terminal pairs.
For a short wing the same degree argument applies within its balanced
piece even though the whole wing need not be bipartite. Thus the
exclusions of Lemma~\ref{combine} and the seam argument apply directly.
The actual deletion paths are checked independently of those exclusions.
\begin{center}
\begin{tabular}{@{}rrll@{}}
\toprule
Order & Girth & Blocks & Deleted vertices tested\\
\midrule
480 & 8 & Short & $0$--$479$\\
1100 & 8 & Three marks, bipartite & $0$--$1099$\\
1958 & 11 & Short & $0$--$1957$\\
4460 & 12 & Three marks, bipartite & $0$--$4459$\\
\bottomrule
\end{tabular}
\end{center}
This gives 7,998 independently readable paths. To inspect one, run
\texttt{python3 -B checks/delete.py 480 28}. The checker also tests
simplicity, cubic degrees, exact girth by edge suppression and the
stated bipartitions. The connectivity conclusions use the proof.

\newpage
\lead{Formal scope}
\texttt{Wing.lean} checks the 21 positive selections, exhausts the
four-terminal matching calculation and proves enumeration coverage
for injections from the specified left class to neighbouring right
vertices. \texttt{Transfer.lean} proves arithmetic and local implications
for adjacent splits, competing blocks under the pairing conditions,
both odd returns, the division into even source orders, the vertex sum
and the numerical part of the supplement's order bound. These checks
use Lean 4.24.0 with its standard library. The graph interpretations,
the lifting and recovery arguments and the uniform estimates here are
written proofs. The end-to-end results for the earlier hypohamiltonian
families in \cite{cubic} do not formalise the present path theorems.

\lead{Sources and contribution}
The circular construction is attributed as in \sect{join}. Its proof
here does not rely on a transcription of the 1976 text. The two earlier
preprints \cite{cubic,count} supply the flexible pieces and the
counted constructions. The finite supplement accompanying this paper
records the additional girth-nine through girth-twelve catalogue and its
construction-specific lower bound. The small ladder and the bipartite
wing use Jooken's work \cite{jooken}. Mack Grenfell directed the research.
OpenAI Codex produced the research notes, proofs, checks and this manuscript.
Automated checks and the written arguments have different scopes. No
human verification, peer review or priority is claimed.

\end{document}